\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,left=27mm,right=27mm,top=26mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{openquestion}{Open question}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\g}{\mathfrak g}
\newcommand{\m}{\mathfrak m}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Dergr}{\operatorname{der}_{\mathrm{gr}}}
\newcommand{\Autgr}{\operatorname{Aut}_{\mathrm{gr}}}
\newcommand{\Id}{\operatorname{Id}}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\cC}{\mathcal C}
\newcommand{\Gpart}{\mathcal P}
\usepackage{fancyhdr}
\makeatletter
\renewcommand*\l@section[2]{\@dottedtocline{1}{0pt}{1.7em}{#1}{#2}}
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-3.1ex \@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}%
 {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2.7ex \@plus -.8ex \@minus -.2ex}{1.1ex \@plus .2ex}%
 {\normalfont\normalsize\bfseries}}
\makeatother
\hypersetup{pdftitle={Fano manifolds with semipositive tangent bundle},
pdfauthor={Kefeng Liu, Xiaokui Yang and Liangdi Zhang},
pdfsubject={The weak Hermitian Campana--Peternell conjecture}}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{theorem}{\par\Needspace{4\baselineskip}}
\AtBeginEnvironment{lemma}{\par\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\par\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\par\Needspace{4\baselineskip}}
\AtBeginEnvironment{example}{\par\Needspace{4\baselineskip}}
\makeatletter
\AtBeginEnvironment{proof}{\@beginparpenalty\@M}
\makeatother
\usepackage{enumitem}
\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=2.2em,label=(\arabic*)}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{0pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}%
}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Fano manifolds with semipositive tangent bundle\par}
\vspace{11pt}
{\large\scshape Kefeng Liu, Xiaokui Yang and Liangdi Zhang\par}
\end{center}

\begin{abstract}
We prove the weak Hermitian Campana--Peternell conjecture:
a compact Hermitian manifold with Griffiths semipositive Chern
curvature and strictly positive first Chern--Ricci form is
rational homogeneous. In fact, a complex Fano manifold is rational
homogeneous if and only if its tangent bundle admits a smooth
Griffiths semipositive Hermitian metric.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:introduction}

In 1979, Mori \cite{Mori79} proved Hartshorne's conjecture
\cite[Chapter~III, Problem~2.3]{Hart70}: a complex projective
manifold with ample tangent bundle is isomorphic to projective
space. What happens if the tangent bundle is only numerically
effective (nef)?

Every rational homogeneous manifold $G/P$ is Fano, and the
infinitesimal action of $G$ generates its tangent bundle
\cite[Propositions~2.1 and~2.6]{MOSWW}. In particular, its tangent
bundle is nef. In 1991, Campana and Peternell \cite[p.~170]{CP91}
conjectured that every Fano manifold with nef tangent bundle is
rational homogeneous.

By Demailly, Peternell and Schneider \cite[Theorem~3.14]{DPS94},
every compact K\"ahler manifold with nef tangent bundle admits
a finite \'etale cover whose Albanese map is a smooth fibration.
The fibres are Fano manifolds with nef tangent bundle.

The conjecture holds in dimensions at most four
\cite[Theorem~6.1]{DPS94}, \cite[Corollary~4.4 and Theorem~4.5]{MOSWW}.
In dimension five, Watanabe \cite[Theorem~1.2]{Wat5} proved it for
Picard number $\rho(X)>1$ and Kanemitsu \cite[Theorem~0.2]{Kan5}
for $\rho(X)=1$.

In arbitrary dimension, Kanemitsu \cite[Theorem~0.2]{KanRho}
proved the conjecture for $\rho(X)>\dim X-5$. For sixfolds of
Picard number one, Watanabe \cite[Theorem~2.4]{WatCoindex}
treated the case where the least anticanonical degree of a
rational curve is four. A proof for all sixfolds was announced
in \cite[Theorem~1.1]{OpenAI26}.

In K\"ahler geometry, Frankel \cite[p.~165]{Fra61} conjectured
that a compact K\"ahler manifold of positive sectional curvature
is biholomorphic to projective space. Siu and Yau \cite{SY80}
proved this under the weaker assumption of positive holomorphic
bisectional curvature. By Mok's uniformization theorem
\cite[Main Theorem]{Mok88}, a Fano manifold with a K\"ahler
metric of nonnegative bisectional curvature is a product of
projective spaces and irreducible compact Hermitian symmetric
spaces of rank at least two.

We consider Hermitian metrics on $T_X=T^{1,0}X$ without assuming
the K\"ahler condition. Such a metric $h$ is Griffiths semipositive
if its Chern curvature $R$ satisfies
\begin{equation}\label{eq:positivity}
 R(\xi,\bar\xi,\eta,\bar\eta)
 :=h(R(\xi,\bar\xi)\eta,\eta)\ge0
 \qquad(x\in X,\ \xi,\eta\in T_xX).
\end{equation}
The induced metric on the tautological quotient line bundle
$\OO_{\PP(T_X)}(1)$ has semipositive curvature
\cite[Proposition~1.11(iv)]{DPS94}, so $T_X$ is nef.

Yang \cite[Theorems~1.8 and~1.9]{Yang2017} classified compact
complex surfaces satisfying \eqref{eq:positivity}. For compact
Vaisman manifolds satisfying \eqref{eq:positivity}, Li
\cite[Theorem~1.3]{Li26} identified the universal cover as a
quasi-regular K\"ahler cone with its vertex removed.

Ustinovskiy \cite[Conjecture~1.3, p.~5334]{Ustructure} stated the
following Hermitian version of the Campana--Peternell conjecture.

\begin{quote}
\textbf{Weak Hermitian Campana--Peternell conjecture.}
\textit{``Let $(M,g)$ be a Hermitian manifold such that its Chern
curvature $\Omega$ is Griffiths semipositive, and its first
Chern--Ricci form $\rho$ is strictly positive. Then $M$ is
isomorphic to a rational homogeneous space $G/P$, where $G$ is
an algebraic reductive group and $P$ is its parabolic subgroup.''}
\end{quote}

The first Chern--Ricci form $\rho$ is the curvature form of the
induced metric on $-K_M=\det T_M$. Hence a compact manifold
satisfying the assumptions of the conjecture is Fano. Our main
result is the following.

\begin{theorem}\label{thm:main}
Let $X$ be a complex Fano manifold. The following are equivalent.
\begin{enumerate}
\item $T_X$ admits a smooth Griffiths semipositive Hermitian metric.
\item $T_X$ is generated by its global holomorphic sections.
\item $X$ is rational homogeneous.
\end{enumerate}
\end{theorem}

The implication from \textup{(1)} to \textup{(3)} settles the weak
Hermitian conjecture for compact manifolds. The first Chern--Ricci
form of the given metric may degenerate (Example~\ref{ex:ramification}).

On a Fano manifold, however, \textup{(1)} is equivalent to the
existence of a metric satisfying both curvature conditions in the
conjecture. Indeed, by Ustinovskiy \cite[Theorem~5.2]{Ustructure},
we can choose a Griffiths semipositive metric whose first
Chern--Ricci form $\rho$ has constant rank. Since $\rho\ge0$ and
$\int_X\rho^n=(2\pi)^n c_1(-K_X)^n>0$ for $n=\dim X$, we have
$\rho>0$.

By Theorem~\ref{thm:main}, the original Campana--Peternell
conjecture is equivalent to an affirmative answer to the following
question.

\begin{openquestion}
If $X$ is Fano and $T_X$ is nef, does $T_X$ admit a smooth
Griffiths semipositive Hermitian metric?
\end{openquestion}

For general vector bundles even ampleness does not suffice.
Du and Xie \cite[Theorem~1.1]{DX26} constructed an ample rank-two
bundle on an abelian surface with no such metric. On each
Hirzebruch surface, Liu and Wan \cite[Theorem~1.1]{LW26} constructed
a slope-stable ample rank-two bundle admitting no smooth strongly
pseudoconvex Finsler metric of semipositive Kobayashi curvature.

\medskip
Let $X$ be a Fano manifold of positive dimension satisfying
\textup{(1)} of Theorem~\ref{thm:main}. We next determine which
contractions give the indecomposable factors of $X$. Its Mori
cone is simplicial and every face contraction is smooth
\cite[Corollary~3.2 and Theorem~3.3]{MOSWW}.

Let $S$ be the set of extremal rays. For $I\subseteq S$, let
$\pi_I$ be the contraction of the face spanned by $I$, with target
$Y_I$ and fibre dimension $e(I)$. Write $e(i)=e(\{i\})$.
Join $i\ne j$ by an edge if
\begin{equation}\label{eq:graph}
 e(\{i,j\})>e(i)+e(j).
\end{equation}
Let $\Gpart$ be the set of connected components of this graph.
For $C\in\Gpart$ put $X_C=Y_{S\setminus C}$.

\begin{theorem}\label{thm:graph}
The contractions $\pi_{S\setminus C}$, $C\in\Gpart$, induce
an isomorphism
\begin{equation}\label{eq:product-main}
 X\simeq\prod_{C\in\Gpart}X_C.
\end{equation}
Each $X_C$ is indecomposable. Up to order and isomorphism, every
decomposition of $X$ into positive-dimensional factors is obtained
by grouping the $X_C$.
\end{theorem}

We now relate the decomposition \eqref{eq:product-main} to the
holonomy of $D=\nabla-T$, where $\nabla$ is the Chern connection
of a Griffiths semipositive metric $h$ on $T_X$ and $T$ is its torsion.

Let $F$ be the sum of the irreducible $D$-parallel subbundles.
By Theorem~\ref{thm:mori-socle}, $F$ generates $T_X$ by Lie
brackets. At $x=(x_C)$ the holonomy of $D$ preserves each summand
$T_{x_C}X_C$ (Lemma~\ref{lem:vertical}).

Write $\m$ and $\m(C)$ for the associated graded Lie algebras
of $T_xX$ and $T_{x_C}X_C$ with respect to the bracket filtration
of $F$. Let $G_0$ and $G_{0,C}$ be the Zariski closures of the
induced holonomy groups on $\m$ and $\m(C)$, respectively. Denote by
\[
 \g=\operatorname{prol}(\m,\Lie G_0),\qquad
 \g(C)=\operatorname{prol}(\m(C),\Lie G_{0,C})
\]
the relative Tanaka prolongations (Section~\ref{sec:prolongation}).

\begin{theorem}\label{thm:split}
For every Griffiths semipositive Hermitian metric on $T_X$,
restriction induces
\[
 G_0\simeq\prod_{C\in\Gpart}G_{0,C},\qquad
 \g\simeq\bigoplus_{C\in\Gpart}\g(C).
\]
The algebra $\g(C)$ is infinite dimensional if and only if
$X_C$ is a projective space. Otherwise $\g(C)$ is finite
dimensional and simple, and $X_C$ is the flag variety of $\g(C)$
associated to the parabolic subalgebra $\g(C)_{\ge0}$.
\end{theorem}

Sections~\ref{sec:holonomy}--\ref{sec:finite-cartan} deal with
the holonomy of $D$ and the relative Tanaka prolongation.
We prove Theorems~\ref{thm:main} and~\ref{thm:graph} in
Section~\ref{sec:finish} and Theorem~\ref{thm:split} in
Section~\ref{sec:factors}.

\section{The torsion-twisted connection}\label{sec:holonomy}

Fix a smooth Hermitian metric $h$ satisfying \eqref{eq:positivity}
on the tangent bundle of a Fano manifold $X$. We take $h$ linear
in the first argument. For its Chern connection $\nabla$ we use
\[
 T(a,b)=\nabla_a b-\nabla_b a-[a,b],\qquad
 R(a,b)=[\nabla_a,\nabla_b]-\nabla_{[a,b]}.
\]
The torsion-twisted connection $D=\nabla-T$ (see, e.g.,
\cite[Definition~3.1 and Remark~3.2]{Ustructure}) satisfies
$D^{0,1}=\bar\partial$ and, for $(1,0)$ fields,
\begin{equation}\label{eq:D}
 D_a b=\nabla_a b-T(a,b)=\nabla_b a+[a,b].
\end{equation}
By Ustinovskiy \cite[Proposition~3.4]{Ustructure},
\begin{equation}\label{eq:twistedcurv}
 R^D(a,\bar b)\xi=R(\xi,\bar b)a,\qquad
 R^D(a,b)\xi=(\nabla_\xi T)(a,b),\qquad (R^D)^{0,2}=0.
\end{equation}

At $x\in X$ put $V=T_xX$. Write $K=\Hol_x(D)$ and
\[
 H=\overline K^{\mathrm{Zar}}\subseteq\GL(V),\qquad
 \mathfrak a_x=\operatorname{span}_{\CC}\Lie(K)\subseteq\Lie H,
\]
where $\Lie(K)$ is the real holonomy algebra. A Fano manifold is
rationally connected \cite[Theorem~0.1]{KMM} and simply connected
\cite[Proposition~2.3]{Kol00}. Thus $K$ and $H$ are connected.
We omit the subscript $x$ when the base point is fixed.

\begin{lemma}\label{lem:holreduction}
Let $D$ be any smooth complex connection on $T_X$ with
$D^{0,1}=\bar\partial$. Parallel transport defines a holomorphic
$H$-reduction of the frame bundle. In particular, $H$-submodules
of $V$ correspond to holomorphic $D$-parallel subbundles of $T_X$.
Moreover,
\begin{equation}\label{eq:derivedactual}
 [\Lie H,\Lie H]\subseteq\mathfrak a.
\end{equation}
\end{lemma}
\begin{proof}
By Chevalley's theorem \cite[I, Theorem~8.57]{Milne}, $H$ is
the stabilizer of a line in a rational $\GL(V)$-module. Parallel
transport of the line is path-independent and defines a holomorphic
line subbundle since $D^{0,1}=\bar\partial$. This gives the reduction.
The same argument applies to each $H$-submodule.

Since $K$ normalizes $\mathfrak a$, so does $H$. The action of
$K$ on $\Lie H/\mathfrak a$ has zero differential and hence is
trivial by connectedness. By density $H$ acts trivially as well,
which gives \eqref{eq:derivedactual}.
\end{proof}

\subsection{Holonomy along rational curves}

Let $h(t)$ solve Ustinovskiy's Hermitian curvature flow
\cite[Section~4, (2)]{Ustructure} with $h(0)=h$. The flow exists
for a short time and preserves \eqref{eq:positivity}
\cite[Theorem~5.1]{Uflow}. Write $R_t$, $D_t$ and $\mathfrak a_{x,t}$
for $R$, $D$ and $\mathfrak a_x$ computed with $h(t)$.

For a path $\gamma$ from $x$ to $y$, let $P_{\gamma,t}$ denote
$D_t$-parallel transport. By Ambrose--Singer \cite{AS},
$\mathfrak a_{x,t}$ is the complex span of the operators
\[
 A_{\gamma,t}(u,v)=P_{\gamma,t}^{-1}R^{D_t}_y(u,v)P_{\gamma,t}
\]
as $\gamma$ varies and $u,v$ range over the complexified real
tangent space at $y$.

At $t>0$, Ustinovskiy's strong maximum principle
\cite[Theorem~5.2]{Uflow}, in the form of
\cite[proof of Theorem~5.2, p.~5348]{Ustructure}, gives two
properties of the sets
\[
 \mathcal Z_x(t)=
 \{\xi\otimes h(t)(\cdot,\eta):\xi,\eta\in T_xX,\,
   R_t(\xi,\bar\xi,\eta,\bar\eta)=0\}.
\]
They are invariant under $D_t$-parallel transport, and
$\tr(\Phi R^{D_t}_x)=0$ for every $\Phi\in\mathcal Z_x(t)$.

\begin{lemma}\label{prop:null}
For $t>0$ and $\xi\in T_xX$,
\begin{equation}\label{eq:kernel}
 \ker R_t(\xi,\bar\xi)=(\mathfrak a_{x,t}\xi)^{\perp_{h(t)}}.
\end{equation}
\end{lemma}
\begin{proof}
If $\eta\in\ker R_t(\xi,\bar\xi)$, then
$\Phi=\xi\otimes h(t)(\cdot,\eta)\in\mathcal Z_x(t)$.
With $P=P_{\gamma,t}$, we have
\[
 P\Phi P^{-1}\in\mathcal Z_y(t),\qquad
 h(t)(A_{\gamma,t}(u,v)\xi,\eta)
 =\tr(P\Phi P^{-1}R^{D_t}_y(u,v))=0.
\]
Hence $\eta\perp\mathfrak a_{x,t}\xi$.

Conversely, \eqref{eq:twistedcurv} gives
$R_t(\xi,\bar\xi)\eta=R^{D_t}(\eta,\bar\xi)\xi\in\mathfrak a_{x,t}\xi$
for every $\eta$. Taking orthogonal complements gives the reverse
inclusion since $R_t(\xi,\bar\xi)$ is self-adjoint.
\end{proof}

For a nonconstant $f\in\Hom(\PP^1,X)$, let $E=f^*T_X$ and
let $L_f\subset E$ be the saturation of $\im df$. Put
\[
 Q=E/L_f,\qquad d(f)=\deg E,\qquad b(f)=\deg L_f-2.
\]
Thus $b(f)$ counts the zeros of $df$ with multiplicity. The
positive summands in a splitting of $E$ span the subbundle $B_f$
given by
\[
 B_f(z)=\bigcap_{\alpha\in H^0(\PP^1,E^*)}\ker\alpha_z.
\]

\begin{proposition}\label{lem:degree}
For $x=f(z)$, $0\ne\xi\in (L_f)_z$ and every time $t\ge0$ along
the flow,
\begin{equation}\label{eq:degree}
 \im R_t(\xi,\bar\xi)\subseteq\mathfrak a_{x,t}\xi\subseteq B_f(z),
 \qquad d(f)\ge1+b(f)+\dim\mathfrak a_{x,t}\xi.
\end{equation}
The first inclusion is an equality for $t>0$. Moreover,
\begin{equation}\label{eq:defect}
 d(f)=1+b(f)+\rank B_f+h^1(\PP^1,Q^*).
\end{equation}
The last term vanishes precisely when each summand in the
splitting of $Q$ has degree $0$ or $1$.
\end{proposition}
\begin{proof}
Write $\alpha=h(t)(\cdot,v)$ for $\alpha\in H^0(E^*)$.
For the dual Chern connection $\nabla^t$ the Bochner formula gives
\[
 \partial_z\partial_{\bar z}|\alpha|^2
 =|\nabla^t_z\alpha|^2+R_t(f_z,\overline{f_z},v,\bar v)\ge0.
\]
Compactness forces both terms to vanish. Thus $\alpha$ is
Chern-parallel. By semipositivity it annihilates
$\im R_t(\xi,\bar\xi)$ where $df\ne0$, hence everywhere by
continuity in a local frame of $L_f$.

Formula \eqref{eq:twistedcurv} gives the first inclusion in
\eqref{eq:degree}. For $t>0$, \eqref{eq:kernel} gives
\[
 A_{\gamma,t}(u,v)\xi\in\mathfrak a_{x,t}\xi
   =\im R_t(\xi,\bar\xi)\subseteq B_f(z).
\]
Fix $\gamma,u,v$. The operator $A_{\gamma,t}(u,v)$ varies smoothly
with $t$, and $B_f(z)$ is fixed. Passing to $t=0$ and then taking
complex spans gives $\mathfrak a_{x,0}\xi\subseteq B_f(z)$.

Since $H^0(L_f^*)=0$ and $E$ is nef,
\[
 h^0(Q^*)=h^0(E^*)=\rank E-\rank B_f.
\]
Riemann--Roch for $Q^*$ gives \eqref{eq:defect}, hence the degree
bound. Splitting the nef bundle $Q$ gives the vanishing criterion.
\end{proof}

\begin{example}\label{ex:ramification}
The first inclusion in \eqref{eq:degree} can be strict at $t=0$.
Equip $T_{\PP^1}\simeq\OO(2)$ with the pullback of the Fubini--Study
metric on $\OO(1)$ by the map $f([s:t])=[s^2:t^2]$. The curvature
vanishes at the ramification points. Since it is positive elsewhere,
Ambrose--Singer gives $\mathfrak a_x=\CC$ at every point.
\end{example}

\subsection{A direct proof for general curves}

For Theorem~\ref{thm:main}, the degree bound on a general rational
curve suffices. We give a proof in this case without using the flow.

Fix a component $M$ of nonconstant maps in $\Hom(\PP^1,X)$
and a coordinate $z$ at $o\in\PP^1$. Set
\[
 j(f)=f_z(o),\qquad
 \cC=\overline{j(M)}^{\,\mathrm{Zar}}_{\mathrm{red}}\subset T_X.
\]
Reparametrizations fixing $o$ make $\cC$ a cone. All maps are
free, so $M$ is smooth, $T_fM=H^0(E)$ and evaluation at $o$
is submersive \cite[Lemma~2.8 and its proof]{MOSWW}.

\begin{lemma}\label{lem:velocity}
In the splitting of $T(T_X)$ defined by $D$, for $x=f(o)$,
\begin{equation}\label{eq:jet}
 dj_f(s)=\bigl(s(o),\nabla_{\partial_z}s(o)\bigr),\qquad
 \im dj_f=T_xX\oplus B_f(o).
\end{equation}
\end{lemma}
\begin{proof}
For a variation with field $s$, \eqref{eq:D} gives
$D_s f_z=\nabla_{\partial_z}s$. Each $\alpha\in H^0(E^*)$ is
Chern-parallel by the Bochner formula and $\alpha(s)$ is constant.
Thus $\nabla_{\partial_z}s(o)\in B_f(o)$. Evaluation is onto, and
sections vanishing at $o$ realize every derivative in $B_f(o)$.
\end{proof}

\begin{proposition}\label{prop:jets}
Parallel transport by $D$ preserves $\cC$. For general $f\in M$,
\eqref{eq:degree} holds for $t=0$, $x=f(o)$ and $\xi=f_z(o)$.
\end{proposition}
\begin{proof}
The connected group $\Aut(\PP^1)$ preserves the irreducible
component $M$, so a general $f$ is unramified at $o$.
By generic smoothness and \eqref{eq:jet}, there is a dense open
set $U\subseteq M$ such that for $f\in U$ and $x=f(o)$,
\[
 0\ne\xi=j(f)\in\cC_{\rm reg},\qquad
 T_\xi\cC=\im dj_f=T_xX\oplus B_f(o).
\]
The constructible set $j(U)$ contains a dense Zariski open
subset of $\cC$, hence is dense in $\cC_{\rm reg}$ in the usual
topology. By continuity, the horizontal lift $Y$ of any local
real vector field on $X$ is tangent to $\cC_{\rm reg}$.

Let $k=\dim_{\mathbb R}\cC_{\rm reg}$. For any test $(k+1)$-form
$\psi$, the restriction of $\iota_Y\psi$ to $\cC_{\rm reg}$
vanishes by tangency. Thus $\iota_Y[\cC]=0$. Since $[\cC]$ is
closed \cite[Chapter~III, Theorem~2.7]{Dem}, Cartan's formula
gives $\mathcal L_Y[\cC]=0$.

The local flow of a time-dependent horizontal lift therefore
preserves $[\cC]$ and its support $\cC$. For a path $\gamma$ from $x$
to $y$, extend its velocity locally to a time-dependent vector
field on $X$. The horizontal flow induces parallel transport.
Subdividing $\gamma$ and applying the same argument to its
reverse gives
\[
 P_{\gamma,0}(\cC\cap T_xX)=\cC\cap T_yX.
\]

For $f\in U$ and $A\in\Lie K$, the curve $\exp(tA)\xi$ lies
in $\cC\cap T_xX$. Its derivative at zero belongs to the
vertical part $B_f(o)$ of $T_\xi\cC$. Taking complex spans
gives $\mathfrak a_x\xi\subseteq B_f(o)$. By
\eqref{eq:twistedcurv} and Ambrose--Singer \cite{AS},
$R(\xi,\bar\xi)\eta=R^D(\eta,\bar\xi)\xi\in\mathfrak a_x\xi$
for every $\eta\in T_xX$. Formula \eqref{eq:defect} now gives
the degree bound in \eqref{eq:degree}.
\end{proof}

\subsection{Parallel brackets and face contractions}\label{sec:brackets}

The next two results hold for any Hermitian metric.

\begin{lemma}\label{lem:torsionderivative}
For $(1,0)$ vectors $u,a,b$,
\begin{align}
 (D_uT)(a,b)&=R^D(u,b)a-R^D(u,a)b,\label{eq:DT10}\\
 (D_{\bar u}T)(a,b)&=R^D(a,\bar u)b-R^D(b,\bar u)a.
 \label{eq:DT01}
\end{align}
\end{lemma}
\begin{proof}
By the Bianchi identities \cite[Proposition~2.4]{Ustructure}
and \eqref{eq:twistedcurv},
\[
 \begin{aligned}[b]
 (D_uT)(a,b)
 &= (\nabla_uT)(a,b)+\sum_{\rm cyc}T(T(u,a),b)\\
 &= (\nabla_aT)(u,b)-(\nabla_bT)(u,a)=R^D(u,b)a-R^D(u,a)b,\\
 (D_{\bar u}T)(a,b)&=R(b,\bar u)a-R(a,\bar u)b
 =R^D(a,\bar u)b-R^D(b,\bar u)a.
 \end{aligned}
 \qedhere
\]
\end{proof}

\begin{proposition}\label{prop:bracket}
If $A,B\subseteq T_X$ are parallel subbundles, the tensor
$\mathcal B_{A,B}(a,b)=[a,b]\bmod(A+B)$ is parallel.
For a parallel subbundle $F$, the derived filtration
\begin{equation}\label{eq:derivedflag}
 F^0=0,\qquad F^1=F,\qquad F^{j+1}=F^j+[F,F^j]
\end{equation}
consists of parallel holomorphic subbundles with parallel graded
brackets. Its stable term is the smallest regular foliation
containing $F$.
\end{proposition}
\begin{proof}
As $[a,b]=D_ab-D_ba+T(a,b)$, the tensor $\mathcal B_{A,B}$
is the image of $T$ modulo $A+B$. Since $R^D$ preserves $A$
and $B$, \eqref{eq:DT10} and \eqref{eq:DT01} give
$(DT)(a,b)=0$ modulo $A+B$.

Inductively, $F^{j+1}/F^j$ is the image of the parallel tensor
$\mathcal B_{F,F^j}$. It has constant rank and is holomorphic
because $D^{0,1}=\bar\partial$. Jacobi gives
$[F^i,F^j]\subseteq F^{i+j}$. The stable term is therefore
involutive, and every foliation containing $F$ contains it.

Since $F^i+F^j\subseteq F^{i+j-1}$, projecting $\mathcal B_{F^i,F^j}$
modulo $F^{i+j-1}$ gives the parallel graded bracket
\[
 [\,\cdot\,,\,\cdot\,]_{\gr}\in
 \Hom\bigl((F^i/F^{i-1})\otimes(F^j/F^{j-1}),F^{i+j}/F^{i+j-1}\bigr).
 \qedhere
\]
\end{proof}

When $F$ generates $T_X$, the graded Lie algebra
\[
 \m(x)=\gr_F T_xX,\qquad \m_{-j}(x)=F_x^j/F_x^{j-1},
\]
is called the symbol of $F$ at $x$. Parallel transport identifies
the symbols at any two points.

We now assume \eqref{eq:positivity}. For each $I\subseteq S$ put
\[
 E_I=\ker d\pi_I,\qquad \rank E_I=e(I).
\]
Thus $E_\varnothing=0$ and $E_S=T_X$. We omit braces for
singletons. The contractions $\pi_I$ are
smooth with connected fibres. Their bases and fibres are Fano
with nef tangent bundles \cite[Theorem~3.3]{MOSWW}.

\begin{lemma}\label{lem:vertical}
Each $E_I$ is parallel.
\end{lemma}
\begin{proof}
Write $q=d\pi_I$. On a fibre $B=\pi_I^{-1}(y)$ each
$\lambda\in T_y^*Y_I$ gives a holomorphic section $\lambda q$ of
$T_X^*|_B$. Its squared norm is plurisubharmonic, hence constant.
The same Bochner formula as in Proposition~\ref{lem:degree}
makes $\lambda q$ Chern-parallel on $B$.

For a vertical field $v$ and any $(1,0)$ field $u$, submersion
coordinates give
\[
 \lambda(q\nabla_vu)=v(\lambda(qu))=\lambda(q[v,u]).
\]
Thus $D_uv=\nabla_vu+[u,v]$ is vertical. The $(0,1)$ assertion
follows from holomorphicity of $E_I$.
\end{proof}

Druel's theorem for weak Fano manifolds
\cite[Theorem~1.3]{Druel} identifies every regular holomorphic
foliation on $X$ with the relative tangent bundle of a smooth
morphism to a projective manifold. Passing to the Stein
factorization gives connected fibres. The pullback of an ample
class on the base cuts out the contracted face. Thus every such
foliation is an $E_I$.

\begin{proposition}\label{prop:mori}
For $I,J\subseteq S$,
\begin{equation}\label{eq:facelattice}
 E_I\cap E_J=E_{I\cap J}.
\end{equation}
The sum of the $E_i$ for $i\in I$ is direct and its bracket closure
is $E_I$.
\end{proposition}
\begin{proof}
The intersection is parallel, hence has constant rank. It is
involutive, and its tangent curves are precisely those contracted
by both $\pi_I$ and $\pi_J$. Druel's theorem gives
\eqref{eq:facelattice}. In particular,
\[
 E_i\cap\sum_{j\ne i}E_j
 \subseteq E_i\cap E_{S\setminus\{i\}}=0.
\]
By Proposition~\ref{prop:bracket}, the bracket closure of
$\bigoplus_{i\in I}E_i$ is a regular foliation contained in $E_I$.
The corresponding face contains every ray in $I$. It is therefore
the face spanned by $I$.
\end{proof}

\section{Extremal rays and the graded tangent bundle}\label{sec:socle}

In this section and the next, let $X$ be a positive-dimensional
Fano manifold with nef tangent bundle and $D$ a smooth complex
connection on $T_X$ with $D^{0,1}=\bar\partial$. We assume the
two properties proved for $\nabla-T$ in Section~\ref{sec:brackets}.
\begin{enumerate}
\item Each $E_I$ is parallel.
\item The bracket tensor of any two parallel subbundles is parallel.
\end{enumerate}
Under these assumptions the filtration argument in
Proposition~\ref{prop:bracket} and the proof of
Proposition~\ref{prop:mori} still apply.

Fix $x\in X$ and let $V$, $H$ and $\mathfrak a$ be as in
Section~\ref{sec:holonomy}. We identify each $H$-submodule of
$V$ with its parallel bundle by Lemma~\ref{lem:holreduction}.

\subsection{Irreducible submodules and extremal rays}

Let $U=R_u(H)$. The socle, or sum of the irreducible submodules,
is
\[
 W=\operatorname{Soc}_H(V)=V^U.
\]
Indeed, the $U$-fixed space of each irreducible submodule is
nonzero and $H$-invariant. Conversely, $V^U$ is completely
reducible under $H/U$. Write $F$ for the parallel bundle with
fibre $W$ at $x$.

Choose a Levi subgroup $L\subset H$ and put $Z=Z(L)^0$.
Every character of $H$ is trivial on $U$ and $[L,L]$, hence
determined by its restriction to $Z$.

\begin{lemma}\label{lem:relative-socle-determinant}
Let $A\subseteq W$ be irreducible with bracket closure $E_I$.
For the filtration \eqref{eq:derivedflag} of $A$, put
$r=\rank A$ and $w=\sum_{k\ge1}k\,\rank(A^k/A^{k-1})$. Then
\begin{equation}\label{eq:relative-socle-determinant}
  (\det E_I)^{\otimes r}\simeq(\det A)^{\otimes w}.
\end{equation}
Thus $\det A$ has positive degree on every curve contracted by
$\pi_I$, and the character $\chi_A$ of $Z$ on $A$ is nontrivial.
\end{lemma}
\begin{proof}
The iterated bracket maps $A^{\otimes k}$ onto $A^k/A^{k-1}$
and is $H$-equivariant by density. Thus $Z$ acts on this quotient
by $\chi_A^k$. Consequently
\[
  (\det E_I)|_Z=\chi_A^w,\qquad (\det A)|_Z=\chi_A^r.
\]
Comparing characters of $H$ gives \eqref{eq:relative-socle-determinant}
via the holomorphic reduction. On each fibre $B$ of $\pi_I$,
$\det E_I|_B=-K_B$ is ample. Since $\dim B\ge r>0$, this proves
positivity and rules out $\chi_A=1$.
\end{proof}

\begin{theorem}\label{thm:mori-socle}
Each $E_i$ contains a unique irreducible $H$-submodule $W_i$, and
\begin{equation}\label{eq:mori-socle}
 W=\bigoplus_{i\in S}W_i.
\end{equation}
For every $I\subseteq S$, the sum
$W(I)=\bigoplus_{i\in I}W_i$ bracket-generates $E_I$.
\end{theorem}
\begin{proof}
Let $A\subset V$ be irreducible with bracket closure $E_I$.
For $j\in I$, if $A\cap E_j=0$, then $d\pi_j$ embeds $A$ in
\[
 T_X/E_j\simeq\pi_j^*T_{Y_j}.
\]
On a curve of ray $j$ the target is trivial, so $\det A$ would
have nonpositive degree, contrary to
Lemma~\ref{lem:relative-socle-determinant}. Thus $A\subseteq E_j$
by irreducibility, so $E_I=E_j$ and $I=\{j\}$.

Each $E_i$ contains an irreducible submodule. If $A,B\subseteq E_i$
are two such submodules, both generate $E_i$. Choose $k$ minimal
with $B\subseteq A^k$. Irreducibility gives $B\cap A^{k-1}=0$.
Thus $B$ embeds in $A^k/A^{k-1}$ and $\chi_B=\chi_A^k$.
Interchanging $A$ and $B$ gives $\chi_A=\chi_B^\ell$ for some
$\ell\ge1$. The nontrivial character $\chi_A$ has infinite order.
Thus $k\ell=1$, and $B=A$.

This accounts for every irreducible submodule. Both directness
and the assertion on brackets follow from Proposition~\ref{prop:mori}.
\end{proof}

\subsection{The graded structure group}

Let $\m=\gr_F V$ be the symbol of $F$ at $x$. The Zariski
closure $G_0$ of the induced holonomy group on $\m$ is the
image of $H$ on $\m$. Put $\g_0=\Lie(G_0)$.

\begin{lemma}\label{lem:gradedkernel}
The action of $H$ on $\m$ has kernel $U$. Thus $G_0=H/U$ acts
faithfully on $\m_{-1}=W$, and the graded frame bundle has a
holomorphic $G_0$-reduction.
\end{lemma}
\begin{proof}
Since $W$ generates $\m$, the kernel is the kernel on $W$ and
contains $U$. It acts trivially on every graded quotient of $V$,
so it is unipotent and therefore equals $U$.
Passing from the holomorphic $H$-frames of
Lemma~\ref{lem:holreduction} to their graded frames gives the
reduction, as parallel transport preserves the symbol brackets.
\end{proof}

Choose a rational curve $C_j$ spanning each ray $j$. Write
$\chi_i$ for the character of $Z$ on $W_i$, and set
\[
 r_i=\rank W_i,\qquad M_{ij}=c_1(\det W_i)\cdot C_j.
\]

\begin{lemma}\label{lem:ray-matrix}
The matrix $M$ is invertible, with $M_{ii}>0$ and $M_{ij}\le0$
for $i\ne j$. In particular the classes $c_1(\det W_i)$ form a
basis of $N^1(X)_{\mathbb R}$.
\end{lemma}
\begin{proof}
The diagonal entries are positive by
Lemma~\ref{lem:relative-socle-determinant}. For $i\ne j$,
$d\pi_j$ embeds $W_i$ in $\pi_j^*T_{Y_j}$, so $M_{ij}\le0$.

Choose a basis of each $\m_{-k}$ consisting of brackets of length
$k$ in the $W_i$, using bases of the $W_i$ in degree $-1$.
If $b_i$ counts all entries from $W_i$ in these brackets, then
\[
  (\det V)|_Z=\prod_i\chi_i^{b_i},\qquad b_i\ge r_i.
\]
As $(\det W_i)|_Z=\chi_i^{r_i}$, comparison of $H$-characters
after clearing denominators gives
\begin{equation}\label{eq:mori-positive-det-combination}
 c_1(T_X)=\sum_i a_i c_1(\det W_i),\qquad a_i=b_i/r_i>0.
\end{equation}
For $B=\operatorname{diag}(a_i)M$ we obtain
\[
 B_{jj}-\sum_{i\ne j}|B_{ij}|=\sum_i B_{ij}=-K_X\cdot C_j>0.
\]
Strict column diagonal dominance makes $B$, hence $M$, invertible.
The basis assertion follows from $|S|=\rho(X)$.
\end{proof}

\begin{proposition}\label{prop:mori-multigrading}
The homomorphism $(\chi_i)_{i\in S}$ identifies $Z$ with
$\prod_{i\in S}\CC^*$.
A nonzero bracket in $\m$ with $m_i$ entries from $W_i$ has character
$\prod_i\chi_i^{m_i}$. Distinct multiplicity vectors give distinct
characters.
\end{proposition}
\begin{proof}
The map is injective by Lemma~\ref{lem:gradedkernel}. A proper
subtorus would give a nontrivial integral relation among the
$\chi_i$, hence among the $\chi_i^{r_i}$ after taking a common
power. The corresponding relation among the determinant
characters of $H$ contradicts Lemma~\ref{lem:ray-matrix} on
taking Chern classes. The bracket formula follows by equivariance.
\end{proof}

\begin{lemma}\label{lem:actual}
At every point we have $\mathfrak a=\Lie(H)$. The group $G_0$ contains
the grading torus acting by $t^{-j}$ on $\m_{-j}$.
\end{lemma}
\begin{proof}
Take $t^{-1}$ in each coordinate of $Z$ in
Proposition~\ref{prop:mori-multigrading}. This gives the grading
torus. Its infinitesimal generator $E$ has weight $-j$ on
$F_x^j/F_x^{j-1}$. Since $\Lie(U)$ strictly lowers the filtration
index, $\ad E$ has only positive weights on $\Lie(U)$. Writing
$\mathfrak h=\Lie(H)$, we get by \eqref{eq:derivedactual}
\[
 \Lie(U)=[E,\Lie(U)]\subseteq[\mathfrak h,\mathfrak h]
   \subseteq\mathfrak a.
\]
The abelianization of $\mathfrak h$ is therefore $\Lie Z$.
The differentials $\tau_i$ of the determinant characters
on $W_i$ form a basis of its dual,
since their restrictions to $\Lie(Z)$ are $r_i\,d\chi_i$.

If $\mathfrak a\ne\mathfrak h$, some nonzero $\sum_i c_i\tau_i$
annihilates $\mathfrak a$. Transporting curvature to $x$ gives,
by Ambrose--Singer and parallelism of the $W_i$,
\[
 \sum_i c_i\tr R^{D|W_i}=0.
\]
Chern--Weil theory and integration over the $C_j$ then give
$\sum_i c_iM_{ij}=0$ for all $j$, contrary to
Lemma~\ref{lem:ray-matrix}.
\end{proof}

\subsection{The symbol of a face}\label{sec:face}

For $0\ne\alpha\in\mathbb Z_{\ge0}^{S}$ put
$|\alpha|=\sum_i\alpha_i$ and $\supp\alpha=\{i:\alpha_i>0\}$.
Write $\m[\alpha]\subseteq\m_{-|\alpha|}$ for the weight space
of $\prod_i\chi_i^{\alpha_i}$, and $\m(I)$ for the subalgebra
generated by $W(I)$.

\begin{lemma}\label{lem:face-filtration}
The filtration $F_I^k$ generated by $W(I)$ satisfies
$F_I^k=E_I\cap F^k$. At $x$,
\begin{equation}\label{eq:face-symbol}
 \gr E_I=\m(I)=\bigoplus_{\supp\alpha\subseteq I}\m[\alpha].
\end{equation}
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:mori-socle}, $F_I^\bullet$ exhausts $E_I$.
At $x$ the bracket maps $W(I)^{\otimes k}$ onto
$F_{I,x}^k/F_{I,x}^{k-1}$, so the grading torus acts there with
weight $-k$. Thus $F_{I,x}^k$ is the sum of the weight spaces
$-1,\ldots,-k$ in $E_{I,x}$. Applying this also to $S$ gives
$F_{I,x}^k=E_{I,x}\cap F_x^k$. Parallel transport gives the bundle
identity.

The associated graded is generated by $W(I)$. By
Proposition~\ref{prop:mori-multigrading}, a bracket has weight
supported in $I$ exactly when all its entries come from $W(I)$.
This gives \eqref{eq:face-symbol}.
\end{proof}

For $\varnothing\ne I\subseteq S$, inclusion-exclusion in
\eqref{eq:face-symbol} gives
\begin{equation}\label{eq:support}
 c(I):=\sum_{\supp\alpha=I}\dim\m[\alpha]
       =\sum_{J\subseteq I}(-1)^{|I|-|J|}e(J).
\end{equation}
Thus $c(I)$ depends only on the fibre dimensions. It counts, with
multiplicities, the weights with support exactly $I$.

\begin{lemma}\label{lem:extend}
Let $\varnothing\ne J\subseteq S$ and $j\in S\setminus J$.
If $c(J)>0$, then $c(J\cup\{j\})>0$
if and only if $M_{ij}<0$ for some $i\in J$.
\end{lemma}
\begin{proof}
Put $I=J\cup\{j\}$ and
\[
 Q=E_I\Big/\sum_{i\in J}E_{I\setminus\{i\}}.
\]
The sum in the denominator is parallel and contains $E_j$.
For $j\in K\subseteq I$, the contraction $\pi_K$ factors as
$q_K\circ\pi_j$. Hence $d\pi_j(E_K)=\pi_j^*(\ker dq_K)$.
The numerator and denominator modulo $E_j$ are therefore constant
subspaces along each fibre of $\pi_j$. In particular, $Q$ is
trivial on each such fibre.

Passing to the associated graded preserves $Z$-weights with
multiplicities. By \eqref{eq:face-symbol}, $E_{I\setminus\{i\}}$
contains exactly the weight spaces in $E_I$ with $\alpha_i=0$.
Thus as $Z$-modules,
\[
 Q_x\simeq\bigoplus_{J\subseteq\supp\alpha\subseteq I}\m[\alpha].
\]
Write $(\det Q)|_Z=\prod_{i\in I}\chi_i^{b_i}$. Since $c(J)>0$,
we have $b_i>0$ for every $i\in J$. Moreover, $b_j>0$ precisely
when $c(I)>0$. Comparing characters as in
\eqref{eq:mori-positive-det-combination}, we obtain
\begin{equation}\label{eq:support-degree}
 0=c_1(Q)\cdot C_j
   =\sum_{i\in J}\frac{b_i}{r_i}M_{ij}+\frac{b_j}{r_j}M_{jj}.
\end{equation}
Since $M_{jj}>0$ and $M_{ij}\le0$ for $i\in J$, \eqref{eq:support-degree}
gives the assertion.
\end{proof}

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:face}
For distinct $i,j\in S$, the following are equivalent.
\[
 \textup{(1)}\ e(\{i,j\})>e(i)+e(j),\qquad
 \textup{(2)}\ [W_i,W_j]_{\gr}\ne0,\qquad
 \textup{(3)}\ M_{ij}<0.
\]
In particular $M_{ij}=0$ if and only if $M_{ji}=0$.
For any nonempty $I\subseteq S$, we have $c(I)>0$ if and only
if the subgraph induced by $I$ is connected.
\end{proposition}
\begin{proof}
By \eqref{eq:support}, \textup{(1)} means $c(\{i,j\})>0$.
This is equivalent to \textup{(3)} by Lemma~\ref{lem:extend}
since $c(\{i\})=e(i)>0$. A weight with support $\{i,j\}$ occurs precisely when
\textup{(2)} holds, since $[W_i,W_j]_{\gr}=0$ makes the two
generated subalgebras commute.

If $I$ is disconnected, generators in different components commute,
so $c(I)=0$. If $I$ is connected, start at one vertex and add
the others along a spanning tree. Lemma~\ref{lem:extend} gives
$c(I)>0$ by induction.
\end{proof}

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:complementary}
Let $\mathcal I$ be a partition of $S$ with no edge between
distinct parts. Then
\[
 \m=\bigoplus_{I\in\mathcal I}\m(I),\qquad
 T_X=\bigoplus_{I\in\mathcal I} E_I.
\]
The contractions $\pi_{S\setminus I}$ identify $X$ with
$\prod_{I\in\mathcal I}Y_{S\setminus I}$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:face}, generators from distinct parts
commute. Their subalgebras have disjoint weights by
\eqref{eq:face-symbol} and together generate $\m$.
The direct sum for $T_X$ follows by passing to associated graded
bundles. The same argument gives
\[
 \ker d\pi_{S\setminus I}
 =\bigoplus_{I'\in\mathcal I,\ I'\ne I} E_{I'}.
\]
Thus the product map is a proper local biholomorphism. Its target
is a product of simply connected Fano manifolds, so it is an
isomorphism.
\end{proof}

\section{Infinite prolongation and projective factors}\label{sec:prolongation}

The symbol $\m$ is fundamental, i.e., it is generated by
$W=\m_{-1}$. For $\g_0=\Lie G_0\subseteq\Dergr(\m)$, consider
the relative Tanaka prolongation
\cite[Definition~2.7 and Lemma~2.9]{HL}
\[
 \g=\operatorname{prol}(\m,\g_0)
    =\m\oplus\g_0\oplus\bigoplus_{k>0}\g_k.
\]
Set $\g_{-j}=\m_{-j}$. For $k>0$, $\g_k$ consists of the
degree-$k$ maps $\phi\in\Hom(\m,\bigoplus_{j<k}\g_j)$ satisfying
\[
 \phi([u,v])=[\phi(u),v]+[u,\phi(v)],\qquad [\phi,u]=\phi(u).
\]
Jacobi determines the remaining brackets. Each $\g_k$ is finite
dimensional. Generation by $W$ gives transitivity,
\begin{equation}\label{eq:algebra-transitivity}
 \{x\in\g_k:[x,W]=0\}=\{0\}\qquad(k\ge0).
\end{equation}
The grading element $E$ of Lemma~\ref{lem:actual} satisfies
$[E,x]=kx$ on $\g_k$ by induction.

The Tanaka--Spencer criterion involves the ideal
\[
 \mathfrak h_0
 =\{A\in\g_0:A|_{[\m,\m]}=0\}\subseteq\End(W).
\]
For a prescribed $\g_0$, see Doubrov and Zelenko
\cite[Section~1.3, p.~4]{DZ2026}. For the full derivation algebra,
see Doubrov and Radko \cite[p.~528]{DR}.

\begin{proposition}[Tanaka--Spencer]\label{prop:relative-tanaka-criterion}
The relative prolongation is infinite dimensional if and only if
$\mathfrak h_0$ contains an endomorphism of rank one on $W$.
\end{proposition}

Suppose $\dim\g=\infty$ and take $A\in\mathfrak h_0$ of rank one.
Since $A$ preserves each $W_j$, there is a unique $i$ with
$A|_{W_i}\ne0$.
Put $J=S\setminus\{i\}$.

\begin{lemma}\label{lem:oneblock}
The algebra $\m$ is the direct sum of the commuting ideals
$\m(\{i\})$ and $\m(J)$. The first is abelian or Heisenberg.
The ideal $\mathfrak b$ spanned by the $G_0$-conjugates of $A$
satisfies $\mathfrak b v=W_i$ for every $0\ne v\in W_i$.
\end{lemma}
\begin{proof}
Write $A|_{W_i}=u\otimes\lambda$. For $g\in G_0$,
\[
 (gAg^{-1})v=\lambda(g^{-1}v)\,gu\in\mathfrak b v.
\]
By irreducibility $G_0v$ spans $W_i$, so the coefficient is nonzero
on a dense open subset of $G_0$. Thus the closed subspace
$\mathfrak b v$ contains $G_0u$ and equals $W_i$.

Every $B\in\mathfrak b$ kills $[\m,\m]+W(J)$. For $w$ in this sum,
\[
 [Bv,w]=B[v,w]-[v,Bw]=0.
\]
Hence $[W_i,W(J)]=[W_i,[\m,\m]]=0$. The two ideals commute,
span $\m$ and have disjoint weights by
Proposition~\ref{prop:mori-multigrading}.

Only $W_i$ and $[W_i,W_i]$ can occur in the first ideal.
The dual of the bracket identifies $[W_i,W_i]^*$ with a subspace of
\[
 (\Lambda^2 W_i^*)^{\mathfrak b}
 \subseteq\Hom_{\mathfrak b}(W_i,W_i^*).
\]
Since $\mathfrak b$ acts irreducibly, Schur's lemma gives dimension
at most one, and any nonzero invariant form is nondegenerate.
\end{proof}

Proposition~\ref{prop:face} now shows that $i$ is isolated. For any fibre
$B$ of $\pi_i$, write $b=e(i)$ and let $d_B$ be its pseudoindex,
the least anticanonical degree of a rational curve in $B$. By
adjunction, $-K_B=(-K_X)|_B$.

\begin{lemma}\label{lem:fibre-degree}
Let $f$ be the normalization of a rational curve of degree $d_B$
in $B$, with domain $\PP^1$.
If at some unramified point with image $x$ and tangent $\xi\ne0$
one has
\begin{equation}\label{eq:input-degree}
                 d_B\ge1+\dim\mathfrak a_x\xi,
\end{equation}
then $B\simeq\PP^b$.
\end{lemma}
\begin{proof}
A Fano curve is $\PP^1$. For $b\ge2$ it suffices to prove
$d_B\ge b+1$ by the Cho--Miyaoka--Shepherd-Barron
characterization of projective space
\cite[Theorem~4.1(1)]{MOSWW}. By Lemmas~\ref{lem:actual}
and~\ref{lem:oneblock},
\begin{equation}\label{eq:elementary-input}
 \mathfrak a_x v=\g_0v=W_{i,x}\qquad(0\ne v\in W_{i,x}).
\end{equation}
In the abelian case $E_i=W_i$, so \eqref{eq:input-degree} gives
the required bound.

In the Heisenberg case $b=2m+1$ with $m\ge1$.
The Levi bracket on $W_i|_B$ is nondegenerate with values in
$L=(E_i/W_i)|_B$. Its top exterior power gives
\[
 \det(W_i|_B)\simeq L^m,\qquad -K_B\simeq L^{m+1}.
\]
If $d_B<2m+2$, then $f^*L\simeq\OO(1)$. The projection of $df$
to $f^*L$ vanishes since
\[
 H^0(\PP^1,\Omega^1_{\PP^1}\otimes f^*L)=H^0(\PP^1,\OO(-1))=0.
\]
Thus $\xi\in W_{i,x}$,
and \eqref{eq:input-degree} and \eqref{eq:elementary-input} give
$m+1=d_B\ge2m+1$, a contradiction.
\end{proof}

For the classification of contact Fano manifolds as adjoint
varieties, see \cite[Theorem~1.1]{OAIcontact},
\cite[Theorem~1.1]{HLW26} and \cite[Theorem~1.1]{Fu26}.

\begin{proposition}\label{prop:infinite}
Each rank-one element of $\mathfrak h_0$ is supported on an
isolated vertex $i$. For $J=S\setminus\{i\}$ the pair
$(\pi_J,\pi_i)$ identifies $X$ with $Y_J\times Y_i$.
If $D=\nabla-T$ for a metric satisfying \eqref{eq:positivity},
then $Y_J\simeq\PP^{e(i)}$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:oneblock} isolates $i$. Apply
Lemma~\ref{lem:complementary} to $\{i\}$ and $J$, omitting $J$
if it is empty. A fibre $B$ of $\pi_i$ is then isomorphic to $Y_J$.
Proposition~\ref{lem:degree} applied to a minimal curve of $B$
in $X$ gives \eqref{eq:input-degree}, so Lemma~\ref{lem:fibre-degree}
applies.
\end{proof}

\section{Finite prolongation and homogeneity}\label{sec:finite-cartan}

In the finite-dimensional case we lift the graded reduction to
a holomorphic Cartan geometry. A theorem of Biswas and McKay
\cite[Theorem~4.1]{BM} then identifies $X$ with its model.

Let $X$ be a Fano manifold with a holomorphic filtration
\[
 0=F^0\subset F^1\subset\cdots\subset F^\nu=T_X,\qquad
 [F^i,F^j]\subset F^{i+j},
\]
where $F^j=T_X$ for $j\ge\nu$.
Suppose each symbol is isomorphic to a fixed fundamental algebra
$\m$. Assume that the bundle of graded Lie algebra isomorphisms
from $\m$ to $\gr(T_xX)$ admits a holomorphic reduction to a connected
reductive algebraic group $G_0\subset\Autgr(\m)$ containing the
grading torus. Lemmas~\ref{lem:gradedkernel} and~\ref{lem:actual}
give such a reduction for the socle filtration.

Assume the prolongation relative to $\g_0=\Lie(G_0)$ is finite.
Write
\[
 \g=\bigoplus_{j=-\nu}^{\mu}\g_j,\qquad
 \g^i=\bigoplus_{j\ge i}\g_j,\qquad \mathfrak p=\g^0.
\]
No nonzero ideal of $\g$ lies in $\mathfrak p$. Indeed, such an
ideal would be graded by $\ad E$, and its lowest component would
commute with $W=\m_{-1}$, contrary to \eqref{eq:algebra-transitivity}.
In particular, $\g$ has zero centre since a central element commutes
with $E$ and hence has degree zero.

\subsection{The model group and the normalization}

Since the grading torus fixes only zero in $\m$ and $\g$ is
finite dimensional, we can apply Hwang and Li
\cite[Proposition~2.12]{HL}. They construct a connected algebraic group
$G\subseteq\Aut(\g)$ with Lie algebra $\ad\g$ and a closed
connected subgroup
\[
 P=G_0\ltimes P_+,\qquad P_+=\exp(\ad\g^1),\qquad
 \Lie P=\ad\mathfrak p.
\]
We identify $\g$ with $\ad\g$ and write $\exp Z$ for
$\exp(\ad Z)$. On $\ad\g^1$, exponential and logarithm are
polynomial inverses since positive degrees raise the grading.

The pair $(\g,P)$ is admissible in the sense of
\v Cap \cite[Definition~2.5]{Cap}. Indeed, $P$ preserves the
filtration, $\mathfrak p$ contains no nonzero ideal of $\g$, and
the action of $\mathfrak p$ on $\gr(\g/\mathfrak p)$ has kernel
$\g^1$ by faithfulness of $\g_0$ on $W$.

We need a $P$-invariant complement to the coboundaries in
positive degrees. Since semisimplicity of $\g$ is still to be
proved, we first embed $P$ in a reductive group.

\begin{lemma}\label{lem:radical}
The radical $\mathfrak r$ of $\g$ has no positive component, and
$\mathfrak r_0$ is central in $\g_0$.
\end{lemma}
\begin{proof}
The radical is graded by $\ad E$. Its degree-zero part is a
solvable ideal in the reductive algebra $\g_0$, hence central.
Since $G_0$ is reductive, $\mathfrak r_0$ acts semisimply on $\g$.

For $u\in\mathfrak r_1$ and $v\in W$, Lie's theorem for the
solvable algebra $\mathfrak r+\CC v$ makes $\ad[u,v]$ nilpotent.
It is also semisimple since $[u,v]\in\mathfrak r_0$. Thus
$[u,v]=0$ since $\g$ has zero centre. Transitivity
\eqref{eq:algebra-transitivity} gives $\mathfrak r_1=0$ and then,
inductively, $\mathfrak r_j=0$ for $j>1$.
\end{proof}

\begin{lemma}\label{lem:reductive}
The group $P$ lies in a connected reductive algebraic subgroup
$A\subseteq\Aut(\g)$.
\end{lemma}
\begin{proof}
Let $\mathfrak l=C_\g(\mathfrak r_0)$ and
$\mathfrak b=\mathfrak l\cap\mathfrak r$.
Lemma~\ref{lem:radical} gives $[\mathfrak r_0,\mathfrak p]=0$.
Since $[\mathfrak r_0,\g]\subseteq\mathfrak r$, every nonzero
$\mathfrak r_0$-weight space lies in $\mathfrak r$. Hence
\[
 \mathfrak p\subseteq\mathfrak l,\qquad
 \mathfrak l/\mathfrak b\simeq\g/\mathfrak r.
\]
The character $\lambda(x)=\tr(\ad x|_{\mathfrak b})$ of $\mathfrak l$
vanishes on $\mathfrak b$. Indeed, $\mathfrak b_0=\mathfrak r_0$
is central in $\mathfrak l$ and negative degrees lower the grading.
The character thus factors through a semisimple algebra and is zero.
In particular,
\[
 0=\tr(\ad E|_{\mathfrak b})=\sum_{j<0}j\dim\mathfrak b_j.
\]
It follows that $\mathfrak b=\mathfrak r_0$ and $\mathfrak l$ is
reductive.

Let $A=C_G(\mathfrak r_0)^0$. Its Lie algebra is $\mathfrak l$,
so $P\subseteq A$. The Lie algebra of $R_u(A)$ lies in
$\mathfrak b=\mathfrak r_0$ and acts nilpotently on $\g$.
Since $\mathfrak r_0$ acts semisimply and $\ad$ is faithful,
$R_u(A)$ is trivial.
\end{proof}

Restriction to $\m$ identifies the horizontal cochains
$\mathcal H^q=\Hom(\Lambda^q(\g/\mathfrak p),\g)$ with
$C^q=\Hom(\Lambda^q\m,\g)$ as graded vector spaces. We use the
filtered $P$-action on $\mathcal H^q$ and the Lie algebra
differential $\partial$ on $C^q$, with $(\partial Z)(u)=[u,Z]$.
A cochain in $C^q_\ell$ raises the sum of the input degrees by
$\ell$. Write $C^q_{\ge\ell}=\bigoplus_{k\ge\ell}C^q_k$.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:normal}
There is a graded $P$-invariant subspace $\mathcal N\subset\mathcal H^2$
such that
\begin{equation}\label{eq:complement}
 C^2_\ell=\partial C^1_\ell\oplus\mathcal N_\ell\qquad(\ell>0).
\end{equation}
\end{lemma}
\begin{proof}
We adapt the construction of \v Cap
\cite[Definition~3.3 and Section~3.4, Example~3]{Cap}.
In the group $A$ of Lemma~\ref{lem:reductive}, choose a maximal
compact subgroup $K_A$ containing the grading circle. Fix a
$K_A$-invariant Hermitian form on $\g$. Distinct degrees are
then orthogonal.

On $\Hom(\Lambda^\bullet\g,\g)$ the differential $d_\g$ is
$A$-equivariant by naturality. Its adjoint $\delta_\g$ for the
induced Hermitian form commutes with $K_A$ by unitarity, hence
with $A$ by Zariski density.

Let $r_q$ be restriction to $\m$. Since $\m\perp\mathfrak p$,
$r_q^*$ extends cochains by zero whenever an argument lies in
$\mathfrak p$. Thus $r_qr_q^*=\Id$ and
$\im r_q^*=\mathcal H^q$. As $\m$ is a subalgebra,
\[
 r_{q+1}d_\g=\partial r_q,\qquad
 \delta_\g r_{q+1}^*=r_q^*\partial^*.
\]

The group $P$ preserves $\mathfrak p$ and hence $\mathcal H^2$
even if $\m$ is not $P$-invariant. Since $P\subseteq A$,
$\mathcal N=\mathcal H^2\cap\ker\delta_\g$ is $P$-invariant.
The grading torus in $P$ makes $\mathcal N$ graded.

By the adjoint identity and injectivity of $r_1^*$,
$r_2^*c\in\mathcal N$ exactly when $\partial^*c=0$. Thus
\[
 r_2\mathcal N=\ker\partial^*=(\partial C^1)^\perp.
\]
Since $\partial$ preserves degrees and distinct degrees are
orthogonal, we obtain \eqref{eq:complement} for each $\ell>0$.
\end{proof}

\subsection{Holomorphic Cartan connections}\label{sec:direct-descent}

Hwang and Li \cite[Theorem~2.17]{HL} assume that the bundles
associated to $C^2_\ell/\partial C^1_\ell$ have no nonzero
holomorphic sections for $1\le\ell\le\mu+\nu$. In our setting
Lemma~\ref{lem:normal} makes this vanishing assumption unnecessary.
We adapt the smooth normalization of
\v Cap~\cite[Theorems~4.8 and~4.10]{Cap} to holomorphic coframes.

Choose a local holomorphic graded frame $s$ in the reduction over
$B\subset X$. Let $\pi_-$ be the projection onto $\m$ along
$\mathfrak p$. Consider a holomorphic $\g$-valued one-form
$\alpha$ on $B$ such that $\theta=\pi_-\alpha$ is a filtered
coframe inducing $s^{-1}$. Put
\[
 X_u=\theta^{-1}u,\qquad
 \Omega_\alpha=d\alpha+\tfrac12[\alpha,\alpha],\qquad
 \kappa_\alpha(u,v)=\Omega_\alpha(X_u,X_v).
\]
For $u\in\g_i$, $v\in\g_j$ with $i,j<0$, the symbol bracket gives
\[
 \theta([X_u,X_v])\equiv [u,v]\pmod{\g^{i+j+1}}.
\]
The terms of degree $i+j$ in $\Omega_\alpha(X_u,X_v)$ therefore
cancel. Thus $\kappa_\alpha\in C^2_{\ge1}$.
We call $\alpha$ normal if $\kappa_\alpha$ takes values in $\mathcal N$.

\begin{lemma}\label{lem:local-normal-form}
Every local graded frame $s$ admits a normal form $\alpha$
after shrinking $B$.
\end{lemma}
\begin{proof}
After shrinking $B$, split the filtration holomorphically to
obtain an initial $\m$-valued coframe inducing $s^{-1}$.
For a holomorphic map $b$ into $C^1_{\ge\ell}$, $\ell>0$,
put $\alpha'=\alpha+b\theta$. Since $\pi_-b$ raises degree,
$\theta'=(\Id+\pi_-b)\theta$ induces the same graded frame.

Adapting the calculation of \v Cap
\cite[Proposition~4.3(3) and Theorem~4.4(2)]{Cap}
to local holomorphic coframes gives
\begin{equation}\label{eq:change}
 \kappa_{\alpha'}-\kappa_\alpha
       \equiv\partial b_\ell\pmod{C^2_{\ge\ell+1}}.
\end{equation}
Indeed, for $u\in\g_i$ and $v\in\g_j$ with $i,j<0$,
\[
\begin{aligned}
 (\Omega_{\alpha'}-\Omega_\alpha)(X_u,X_v)
   ={}&(X_ub)(v)-(X_vb)(u)-b\bigl(\theta([X_u,X_v])\bigr)\\
      &+[\alpha(X_u),b(v)]-[\alpha(X_v),b(u)]+[b(u),b(v)].
\end{aligned}
\]
The derivatives have degrees at least $j+\ell$ and $i+\ell$,
respectively, and the last bracket has degree at least $i+j+2\ell$.
Since $\alpha(X_u)-u\in\mathfrak p$, the symbol identity for
$\theta([X_u,X_v])$ gives the component of degree $i+j+\ell$ as
\[
 [u,b_\ell(v)]-[v,b_\ell(u)]-b_\ell([u,v])
       =(\partial b_\ell)(u,v).
\]
Put $L=(\Id+\pi_-b)^{-1}$. Pointwise,
$\kappa_{\alpha'}(u,v)=\Omega_{\alpha'}(X_{Lu},X_{Lv})$.
Since $L-\Id$ raises degree by at least $\ell$ and the curvature
has positive homogeneity, the coframe change affects only
homogeneities $\ge\ell+1$.

By \eqref{eq:complement}, write
$(\kappa_\alpha)_\ell=n_\ell+\partial c_\ell$ with
$n_\ell\in\mathcal N_\ell$. A fixed linear right inverse of
$\partial$ on its image gives a holomorphic choice of $c_\ell$.
Taking $b=-c_\ell$ in \eqref{eq:change} replaces
$(\kappa_\alpha)_\ell$ by $n_\ell$ and preserves all lower
components. Since $C^2_\ell=0$ for $\ell>\mu+2\nu$,
successive corrections starting at $\ell=1$ give a normal form.
\end{proof}

For a holomorphic $P$-valued map $p$ on $B$, put
$\alpha^p=p^{-1}\cdot\alpha+p^{-1}dp$. Its coframe is
$\bar p^{-1}\theta$, where $\bar p$ acts on $\g/\mathfrak p$.
The Maurer--Cartan identity gives
\[
 (\alpha^p)^q=\alpha^{pq},\qquad
 \Omega_{\alpha^p}=p^{-1}\cdot\Omega_\alpha,\qquad
 \kappa_{\alpha^p}=p^{-1}\cdot\kappa_\alpha.
\]
Gauges thus preserve normality and act on graded frames through
$P/P_+=G_0$.

\begin{lemma}\label{lem:positive-gauge}
Two normal forms $\alpha,\beta$ inducing the same graded frame
are related by a unique holomorphic $P_+$-valued gauge $p$
on $B$ with $\beta=\alpha^p$.
\end{lemma}
\begin{proof}
Write $\beta-\alpha=b\theta$. Equality of the graded frames gives
$b\in C^1_{\ge1}$. Suppose $b\in C^1_{\ge\ell}$ with $\ell>0$.
By normality, \eqref{eq:change} and \eqref{eq:complement},
\[
 \partial b_\ell=(\kappa_\beta-\kappa_\alpha)_\ell
      \in\mathcal N_\ell\cap\partial C^1_\ell=\{0\}.
\]
In our convention $[Z,\cdot]=-\partial Z$. Hwang and Li
\cite[Lemma~2.11]{HL} and \eqref{eq:algebra-transitivity}
give, respectively,
\begin{equation}\label{eq:positive-h1-vanishing}
 \ker(\partial|_{C^1_\ell})=\partial\g_\ell,\qquad
 \ker(\partial|_{\g_\ell})=0\qquad(\ell>0).
\end{equation}
Inverting $\partial|_{\g_\ell}$ on its image gives a unique
holomorphic $Z_\ell$ with values in $\g_\ell$ such that
$b_\ell=\partial Z_\ell$.

For a holomorphic map $Y$ into $\g^\ell$ and $u\in\g_i$ with
$i<0$, the local gauge formula gives, as in \v Cap~\cite[Lemma~4.9]{Cap},
\[
 (\alpha^{\exp Y}-\alpha)(X_u)
    \equiv[u,Y_\ell]\pmod{\g^{i+\ell+1}}.
\]
Indeed, in $\exp(-\ad Y)\alpha(X_u)$ the linear term
$-[Y,\alpha(X_u)]$ has component $-[Y_\ell,u]=[u,Y_\ell]$
in degree $i+\ell$.
Higher commutators have degree at least $i+2\ell$, and the
Maurer--Cartan term lies in $\g^\ell\subseteq\g^{i+\ell+1}$.

Taking $Y=Z_\ell$ cancels $b_\ell$ in $\beta-\alpha^{\exp Z_\ell}$.
The coframe change induces the identity on the associated graded,
so the difference still has homogeneity at least $\ell+1$ in the
new coframe. The new form is normal by $P$-invariance of
$\mathcal N$.

Since $C^1_\ell=0$ for $\ell>\mu+\nu$, iteration gives a
holomorphic $P_+$-valued gauge
\[
 p=\exp Z_1\cdots\exp Z_{\mu+\nu},\qquad \beta=\alpha^p.
\]

For uniqueness, let $q$ be a holomorphic $P_+$-valued gauge
with $\alpha^q=\beta$. Then $\alpha^{pq^{-1}}=\alpha$.
If $p\ne q$, the gauge formula gives $\partial Y_\ell=0$ for
the lowest nonzero component $Y_\ell$ of $\log(pq^{-1})$,
contrary to \eqref{eq:positive-h1-vanishing}. Hence $p=q$.
\end{proof}

\begin{proposition}\label{prop:cartan}
For $\mathcal N$ as in Lemma~\ref{lem:normal}, the graded
reduction lifts to a regular normal holomorphic Cartan geometry
of type $(G,P)$, unique up to a unique isomorphism over the
graded reduction.
\end{proposition}
\begin{proof}
Take local frames $s_i$ and normal forms $\alpha_i$ on $B_i$
as in Lemma~\ref{lem:local-normal-form}. If $s_j=s_i a_{ij}$,
then $\alpha_i^{a_{ij}}$ and $\alpha_j$ induce $s_j$.
Lemma~\ref{lem:positive-gauge} gives a unique holomorphic
$P_+$-valued $u_{ij}$ such that
\[
 p_{ij}=a_{ij}u_{ij},\qquad \alpha_j=\alpha_i^{p_{ij}}.
\]
Both $p_{ij}p_{jk}$ and $p_{ik}$ lift $a_{ik}$ and transform
$\alpha_i$ into $\alpha_k$. Hence $p_{ij}p_{jk}=p_{ik}$.

The forms $\omega_i=p^{-1}\cdot\alpha_i+p^{-1}dp$ on $B_i\times P$
glue under these transitions. They are $P$-equivariant,
reproduce fundamental fields and induce the coframe
$\bar p^{-1}\theta_i$ modulo $\mathfrak p$. They therefore define
a regular normal Cartan form.

For two lifts choose local sections over the same $s_i$.
Lemma~\ref{lem:positive-gauge} gives unique local isomorphisms over
the graded reduction. By uniqueness they agree on overlaps.
\end{proof}

\begin{proposition}\label{prop:adjoint}
The Cartan connection of Proposition~\ref{prop:cartan} is flat.
The Lie algebra $\g$ is semisimple and acts faithfully and
transitively on $X$ with parabolic isotropy
$\mathfrak p=\g_{\ge0}$. In particular, $X$ is rational homogeneous.
\end{proposition}
\begin{proof}
Since $X$ is rationally connected, Biswas and McKay
\cite[Theorem~4.1]{BM} identify its Cartan geometry with the flat
model on $G/P$. The infinitesimal kernel is an ideal of $\g$
contained in $\mathfrak p$, hence zero.

The connected solvable radical of $G$ fixes a point of $G/P$
by Borel's fixed point theorem \cite[V, Theorem~3.18]{Milne}.
By normality and transitivity it fixes every point.
Infinitesimal faithfulness gives $\operatorname{rad}\g=0$.
Finally, $P$ is parabolic since $G/P$ is projective.
\end{proof}

\Needspace{10\baselineskip}
\section{Proofs of Theorems~\ref{thm:main} and~\ref{thm:graph}}\label{sec:finish}

\begin{proposition}\label{prop:reduction}
Let $X$ and $D$ be as in Section~\ref{sec:socle}. If $\rho(X)=1$,
assume \eqref{eq:input-degree} at an unramified point of the
normalization of a rational curve of least anticanonical degree.
Then $X$ is rational homogeneous or, for some $i\in S$,
$(\pi_i,\pi_{S\setminus\{i\}})$ identifies $X$ with a product of
two positive-dimensional Fano manifolds.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:mori-socle}, the socle generates $T_X$.
Lemmas~\ref{lem:gradedkernel} and~\ref{lem:actual} give the graded
reduction required in Section~\ref{sec:finite-cartan}. If the
prolongation is finite dimensional, Proposition~\ref{prop:adjoint}
gives homogeneity.

Otherwise Proposition~\ref{prop:infinite} isolates a ray $i$.
For $\rho(X)>1$ the two factors $Y_i$ and
$Y_{S\setminus\{i\}}$ have positive dimension.
For $\rho(X)=1$ the fibre of $\pi_i$ is $X$ itself, so
Lemma~\ref{lem:fibre-degree} gives $X\simeq\PP^{\dim X}$.
\end{proof}

\Needspace{15\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove that \textup{(1)} implies \textup{(3)} by induction on
$\dim X$. The case of a point is clear. Assume $\dim X>0$ and
fix a metric as in \textup{(1)}. Then $T_X$ is nef.
Proposition~\ref{prop:bracket} and Lemma~\ref{lem:vertical}
give the two parallelism properties of $D=\nabla-T$ in
Section~\ref{sec:socle}.

If $\rho(X)=1$, take a general $f\in\Hom(\PP^1,X)$ of least
positive anticanonical degree. By minimality $f$ is birational
onto its image, and by reparametrization we may assume $df_o\ne0$.
Thus Proposition~\ref{prop:jets} gives \eqref{eq:input-degree}.
By Proposition~\ref{prop:reduction} it remains to consider
$X=X_1\times X_2$.

On a slice $X_i$, the differential of the projection realizes
$T_{X_i}$ as a quotient of $T_X|_{X_i}$. Its quotient metric
is Griffiths semipositive \cite[Proposition~1.11(iv)]{DPS94},
so both factors and hence $X$ are rational homogeneous by induction.

The infinitesimal action shows that \textup{(3)} implies
\textup{(2)}. Under \textup{(2)}, evaluation realizes $T_X$ as a
quotient of $H^0(X,T_X)\otimes\OO_X$. Any Hermitian inner product
on $H^0(X,T_X)$ induces a Griffiths semipositive quotient metric.
Thus \textup{(2)} implies \textup{(1)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graph}]
Applying Lemma~\ref{lem:complementary} to the connected
components gives \eqref{eq:product-main}.

Conversely, let $X=\prod_a B_a$. Projection onto $\prod_{b\ne a}B_b$
is a face contraction $\pi_{I_a}$. Since $T_X=\bigoplus_a E_{I_a}$,
the $I_a$ are pairwise disjoint by \eqref{eq:facelattice}.
By \eqref{eq:face-symbol} and \eqref{eq:support},
\[
 0=e(S)-\sum_a e(I_a)
   =\sum_{\substack{\varnothing\ne J\subseteq S\\
                 J\not\subseteq I_a\ \text{for all }a}}c(J).
\]
All summands are nonnegative. By Proposition~\ref{prop:face},
$c(C)>0$ for each connected component $C$ of the graph
\eqref{eq:graph}. Thus each $C$ lies in a unique $I_a$.

By Lemma~\ref{lem:complementary}, the projection onto $B_a$ has
relative tangent bundle $\bigoplus_{b\ne a} E_{I_b}=E_{S\setminus I_a}$.
Thus $B_a\simeq\prod_{C\in\Gpart,\, C\subseteq I_a}X_C$
by uniqueness of the contraction. In particular, each $X_C$
is indecomposable.
\end{proof}

\Needspace{9\baselineskip}
\section{Prolongations of the factors}\label{sec:factors}

Fix a metric $h$ as in Theorem~\ref{thm:split} and put $D=\nabla-T$.
By Theorem~\ref{thm:graph} and Lemma~\ref{lem:face-filtration}, each
slice $X_C$ has tangent bundle $E_C|_{X_C}$ and symbol $\m(C)$.
Thus $\m=\bigoplus_C\m(C)$. The image of $G_0$ on $\m(C)$ is
$G_{0,C}$, since images of algebraic group homomorphisms are closed.

Fix $C\in\Gpart$ and put $J=S\setminus C$. Write
\[
 \rho_J(g)=g|_{W(J)}\quad(g\in G_0),\qquad
 K_C=(\ker\rho_J)^0,\qquad \mathfrak k_C=\Lie K_C.
\]
The group $K_C$ fixes $\m(J)$ pointwise, so it embeds in
$G_{0,C}$ as a connected reductive normal subgroup. It contains
the grading torus of $\m(C)$ by Proposition~\ref{prop:mori-multigrading}.
We shall prove that $K_C=G_{0,C}$.

\begin{lemma}\label{lem:face-projection}
Let $j\notin I$. Then $M_{ji}=0$ for all $i\in I$ if and only if
\begin{equation}\label{eq:projectable}
 [E_I,W_j]\subseteq E_I+W_j.
\end{equation}
In this case $d\pi_I$ trivializes $W_j$ on each fibre.
\end{lemma}
\begin{proof}
Since $E_I\cap W_j=0$, on $B=\pi_I^{-1}(y)$ we have a map
\[
 \gamma(z)=d\pi_I(W_{j,z})\in\Gr(r_j,T_yY_I),\qquad z\in B.
\]
The pullback of the Pl\"ucker line bundle is $(\det W_j)^*|_B$.
The curves in the fibres span the face generated by $I$. Thus
$M_{ji}=0$ for all $i\in I$ precisely when $\gamma$ is constant
on every fibre, which gives the trivialization.
In submersion coordinates,
\[
 d\gamma(v)(d\pi_Iw)=d\pi_I[v,w]\bmod d\pi_I(W_j)
 \quad(v\in E_I,\ w\in W_j).
\]
Hence constancy is equivalent to \eqref{eq:projectable}.
\end{proof}

\begin{lemma}\label{lem:slice-reduction}
On $B=\pi_C^{-1}(y)\simeq X_C$, the filtration
$(E_C\cap F^k)|_B$ of $T_B$ admits a holomorphic graded
$K_C$-reduction.
\end{lemma}
\begin{proof}
For $j\in J$ and $i\in C$ we have $M_{ji}=0$ by
Proposition~\ref{prop:face}. Thus $W(J)|_B$ is trivial by
Lemma~\ref{lem:face-projection}.

Put $L=\rho_J(G_0)$. The induced $L$-reduction of $W(J)|_B$
defines a holomorphic map from $B$ to $\GL(W(J))/L$.
Since $L$ is reductive, the target is Stein by Matsushima
\cite[p.~206, part~B]{Matsushima}. The map is constant by compactness.

Fix a frame in this coset. The graded frames inducing it form a
holomorphic principal $\ker\rho_J$-bundle $\mathcal Q$, since
$\rho_J$ has local holomorphic sections over $L$.

Since $(\ker\rho_J)/K_C$ is finite, $\mathcal Q/K_C$ is a finite
covering of the simply connected $B$. The preimage of one sheet
in $\mathcal Q$ is a holomorphic $K_C$-bundle. Restricting its
frames to $\m(C)$ gives the reduction.
\end{proof}

Put $\mathfrak t_C=\operatorname{prol}(\m(C),\mathfrak k_C)$.

\begin{lemma}\label{lem:factor-finite}
If $\mathfrak t_C$ is finite dimensional, then $K_C=G_{0,C}$,
$\mathfrak t_C$ is simple and $X_C$ is its flag variety for
$(\mathfrak t_C)_{\ge0}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:slice-reduction} and
Proposition~\ref{prop:adjoint}, $\mathfrak t_C$ is semisimple
and $X_C$ is its flag variety. Each simple ideal contributes a
positive-dimensional factor by faithfulness. Indecomposability
therefore implies simplicity.

Since $G_{0,C}$ normalizes $K_C$, its action on $\m(C)$ extends
by prolongation to graded automorphisms of $\mathfrak t_C$.
Each degree-zero derivation is inner, say $\ad a$. It commutes
with $\ad E$, so $[E,a]=0$ by simplicity.
Thus $a\in(\mathfrak t_C)_0=\mathfrak k_C$. Restriction to
$\m(C)$ gives $\Lie G_{0,C}\subseteq\mathfrak k_C$.
Since $K_C\subseteq G_{0,C}$ and both groups are connected,
$K_C=G_{0,C}$.
\end{proof}

\begin{lemma}\label{lem:factor-image}
If $\mathfrak t_C$ is infinite dimensional, then $K_C=G_{0,C}$
and $C=\{i\}$ with $X_C\simeq\PP^{e(i)}$. The symbol $\m(C)$
is abelian or Heisenberg.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:relative-tanaka-criterion}, some
$A\in\mathfrak k_C$ has rank one on $W(C)$ and kills
$[\m(C),\m(C)]$. It kills $\m(J)$ as well, so
$A\in\mathfrak h_0$. Proposition~\ref{prop:infinite} and
Lemma~\ref{lem:oneblock} give the assertions about $C$, $X_C$
and $\m(C)$.

By normality $\mathfrak k_C$ contains all $G_0$-conjugates
of $A$, so it acts irreducibly on $W_i$ by Lemma~\ref{lem:oneblock}.
A complementary ideal in the reductive algebra $\Lie G_{0,C}$
commutes with $\mathfrak k_C$ and hence acts by scalars on $W_i$.
Since $\mathfrak k_C$ contains the grading element and $W_i$
is faithful, this ideal vanishes. Hence $K_C=G_{0,C}$ by connectedness.
\end{proof}

\begin{lemma}\label{lem:projective}
If $X_C\simeq\PP^b$, then $\mathfrak t_C$ is infinite dimensional.
\end{lemma}
\begin{proof}
If $b=1$, the grading element has rank one on $\m(C)=W(C)$,
so Proposition~\ref{prop:relative-tanaka-criterion} applies.
Suppose $b\ge2$ and $\mathfrak t_C$ is finite dimensional.
By Lemma~\ref{lem:factor-finite}, $\mathfrak t_C$ is simple
and acts transitively on $\PP(V)$, $V=\CC^{b+1}$, with isotropy
$(\mathfrak t_C)_{\ge0}$ at a line $\ell$. This action embeds
$\mathfrak t_C$ in $\mathfrak{pgl}(V)\simeq\mathfrak{sl}(V)$.

A Cartan subalgebra containing the grading element lies in
degree zero, so $\ell$ is a weight line. For each nonzero
weight vector $v$, transitivity gives
\[
 V=\CC v+\mathfrak t_Cv.
\]
As root vectors shift weights, every weight space is a line and
any two distinct weights differ by a root. No three weights are
collinear since the root system is reduced.

Let $\lambda_0$ be the weight of $\ell$ and choose two other
weights $\lambda_1,\lambda_2$. Since $\lambda_1-\lambda_0$ and
$\lambda_2-\lambda_0$ are linearly independent, choose a real
linear functional $L$ with $L(\lambda_1)<L(\lambda_0)<L(\lambda_2)$.
After a small perturbation, $L$ separates all weights.

Let $\lambda_+$ and $\lambda_-$ maximize and minimize $L$,
respectively. Applying $L$ shows that only this ordered pair
has difference $\beta=\lambda_+-\lambda_-$.
By faithfulness, nonzero root vectors for $\pm\beta$ act with
rank one between these two weight lines.

Both root vectors kill $\ell$ and have rank one on $V/\ell$.
They lie in the isotropy and have opposite degrees, hence degree
zero. Under the $(\mathfrak t_C)_0$-module identifications
\[
 \m(C)\simeq\mathfrak t_C/(\mathfrak t_C)_{\ge0}
       \simeq T_\ell\PP(V)=\Hom(\ell,V/\ell),
\]
each root vector has rank one on $\m(C)$. By
\eqref{eq:algebra-transitivity} it acts nontrivially on $W(C)$.
Since it preserves degrees, it kills $[\m(C),\m(C)]$.
Proposition~\ref{prop:relative-tanaka-criterion} gives
$\dim\mathfrak t_C=\infty$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
By Lemmas~\ref{lem:factor-finite} and~\ref{lem:factor-image},
$G_0$ contains each coordinate subgroup $K_C=G_{0,C}$.
Since the action on $\m$ is faithful,
\[
 G_0\simeq\prod_C G_{0,C},\qquad \g(C)=\mathfrak t_C.
\]
Lemmas~\ref{lem:factor-finite}--\ref{lem:projective} give the
assertions about $\g(C)$ and $X_C$.

We have the direct sum decomposition in negative degrees by
Lemma~\ref{lem:complementary} and in degree zero by the group
decomposition above. Assume it holds below degree $k>0$.
For $\phi\in\g_k$,
$u\in W(C)$ and $v\in W(C')$ with $C\ne C'$,
\[
 0=\phi([u,v])=[\phi(u),v]+[u,\phi(v)].
\]
The two terms lie in distinct summands and hence vanish separately.
The component of $\phi(u)$ in $\g(C')_{k-1}$ commutes with $W(C')$
and hence vanishes by \eqref{eq:algebra-transitivity}. Thus
$\phi(W(C))\subseteq\g(C)_{k-1}$.

Since $W(C)$ generates $\m(C)$, restriction induces an isomorphism
\[
 \g_k\simeq\bigoplus_C\g(C)_k.
\]
The inverse extends each derivation by zero on the other factors.
The recursive bracket formula makes distinct factors commute.
\end{proof}

\Needspace{12\baselineskip}
For a projective factor the symbol may depend on the metric.
We describe the two possibilities and realize both in odd
dimensions greater than one.

\begin{corollary}\label{cor:models}
If $X_C\simeq\PP^b$, then $C=\{i\}$. For $W=W_i$ the pair
$(\m(C),\Lie(G_{0,C}))$ is one of
\[
 (W,\mathfrak{gl}(W)),\qquad
 (\mathfrak{heis}(W,\sigma),\mathfrak{csp}(W,\sigma)).
\]
In the first case $W$ is abelian of dimension $b$. In the second,
$b=2m+1\ge3$ and $(W,\sigma)$ is symplectic of dimension $2m$.
\end{corollary}
\begin{proof}
Lemmas~\ref{lem:factor-image} and~\ref{lem:projective} give
$C=\{i\}$ and the two possible symbols.

\emph{Abelian case.} Lemma~\ref{lem:slice-reduction} gives
a reductive reduction of $T_{\PP^b}$. This bundle is stable, so
Biswas \cite[p.~775]{Bis} shows that its Hermitian--Einstein
connection preserves the reduction. The Fubini--Study connection
has holonomy $\mathrm U(b)$, as its curvature operators
\[
 R(u,\bar v)=\langle u,v\rangle\Id+u\otimes v^\flat
\]
span $\mathfrak{gl}(W)$. Hence $\mathfrak k_C=\mathfrak{gl}(W)$.

\emph{Heisenberg case.} Write the bracket as $\sigma$ after
identifying the centre with $\CC$. A rank-one element
$u\otimes\lambda$ given by Proposition~\ref{prop:relative-tanaka-criterion}
kills the centre. Thus
\[
 u\otimes\lambda\in\mathfrak k_C\cap\mathfrak{sp}(W,\sigma),
 \qquad \lambda\wedge\sigma(u,\cdot)=0.
\]
Hence $\lambda$ is proportional to $\sigma(u,\cdot)$.
Lemma~\ref{lem:oneblock} gives $\mathfrak k_C u=W$, so $K_Cu$ is
open. Conjugating the rank-one element gives
$v\otimes\sigma(v,\cdot)\in\mathfrak k_C$ for every $v$ in this
orbit. By density and polarization these maps span
$\mathfrak{sp}(W,\sigma)$. The grading element supplies all
scalars, so $\mathfrak k_C=\mathfrak{csp}(W,\sigma)$.
\end{proof}

To realize the second case, we use a quotient metric as in
Ustinovskiy \cite[Example~5.1]{Ustructure}.

\begin{lemma}\label{lem:quotient-distribution}
Let a complex Lie group act transitively and holomorphically on
$X$. Give $T_X$ the quotient metric induced by a Hermitian inner
product on the Lie algebra via evaluation. Every invariant
holomorphic distribution is $D$-parallel.
\end{lemma}
\begin{proof}
At $x$ take $a\perp\ker(\mathrm{ev}_x)$ and let $Z$ be its
fundamental field. The orthogonal lift of $Z$ differs from the
constant section $a$ by a section of $\ker(\mathrm{ev})$ vanishing
at $x$. Its derivative at $x$ thus lies in $\ker(\mathrm{ev}_x)$.
The quotient connection formula \cite[Proposition~1.11(iii)]{DPS94}
gives $(\nabla Z)_x=0$. For a local holomorphic section $s$ of
the distribution,
\[
 (D_Zs)_x=(\nabla_sZ+[Z,s])_x=[Z,s]_x
\]
belongs to the distribution by invariance. Such $Z_x$ span $T_xX$.
\end{proof}

\begin{example}\label{ex:models}
Both symbols occur on $\PP^{2m+1}$ for every $m\ge1$.
The Fubini--Study metric has zero torsion and irreducible holonomy,
so it gives the first pair. For the second take the lines $\ell$
in a symplectic space $(V,\Omega)$ of dimension $2m+2$.
The group $\operatorname{Sp}(V,\Omega)$ acts transitively and
preserves the contact distribution
\[
 \Hom(\ell,\ell^{\perp_\Omega}/\ell)\subset\Hom(\ell,V/\ell).
\]
For the Griffiths semipositive quotient metric from
$\mathfrak{sp}(V,\Omega)$, Lemma~\ref{lem:quotient-distribution}
makes this distribution $D$-parallel. Thus the holonomy on the
tangent space is reducible. Corollary~\ref{cor:models} leaves
only the Heisenberg case.
\end{example}

\medskip
\noindent\textbf{Use of artificial intelligence.}
We used ChatGPT to help develop and check the mathematical
arguments and to edit the manuscript. We take full responsibility
for the contents of this paper.

\Needspace{9\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\urlstyle{same}

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\noindent\textsc{Kefeng Liu}\\
Mathematical Sciences Research Center, Chongqing University of Technology\\
Chongqing 400054, China\\
Email: \href{mailto:kefengliu@cqut.edu.cn}{kefengliu@cqut.edu.cn}

\medskip
\noindent\textsc{Xiaokui Yang}\\
Department of Mathematics and Yau Mathematical Sciences Center\\
Tsinghua University, Beijing 100084, China\\
Email: \href{mailto:xkyang@mail.tsinghua.edu.cn}{xkyang@mail.tsinghua.edu.cn}

\medskip
\noindent\textsc{Liangdi Zhang}\\
Mathematical Sciences Research Center, Chongqing University of Technology\\
Chongqing 400054, China\\
Email: \href{mailto:ldzhang91@163.com}{ldzhang91@163.com}

\par\end{minipage}
\end{document}